\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Trefethen's five-disk probability to twelve certified digits},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\title{Trefethen's five-disk probability to twelve certified digits}
\author{Vamshi Jandhyala}
\date{29 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Unit disks are placed one at a time inside a disk of radius $3$, each new centre uniform on the set of positions where the
new disk fits without overlapping the earlier ones, until no further disk fits. Trefethen asked in 2011 for the
probability $p$ that exactly five disks are placed, to ten digits; his estimate was $p\approx0.053$. In August 2026 Timothy
Chow and ChatGPT reduced the problem to a five-dimensional integral and estimated $p\approx0.05315646$. We prove by a
computer-assisted argument that
\[
0.05315645653918<p<0.05315645653939,
\]
so $p=0.0531564565$ to ten decimal places and $0.053156456539$ to twelve. The proof splits the configurations that can
reach five disks into two types, writes each contribution as an integral over a unit cube with explicit integrands,
isolates the change of formula caused by a third disk as a separate integral on its own domain, and encloses the four
integrals by tensor Gauss--Legendre rules whose remainders are bounded by interval Taylor arithmetic.
\end{abstract}

\section{The question and what was known}

Trefethen's essay \emph{Ten digit problems}~\cite{T} asks the following. Disks of radius $1$ are placed one after another
in a disk of radius $3$. Each new centre is uniform on the set of admissible positions, those where the new disk lies in
the big disk and overlaps no earlier disk, and the process stops when that set is empty. At least three disks always fit,
and six or seven occur with probability zero. Let $p$ be the probability that exactly five disks end up placed. Trefethen
estimated $p\approx0.053$ by simulation and asked for $p$ to ten digits. Timothy Chow put the question on MathOverflow in August
2025~\cite{MO}. Daniel Weber answered the same day with $0.057508$, observing along the way that
some configurations of three disks force two more; Matthew Bolan pointed out in a comment that the value assumes all
placement orders equally likely, which is false, and Weber marked the answer as incorrect. On 5 December 2026 Chow reported in an answer~\cite{MO} that in August 2026
ChatGPT 5.6 Pro had found that five placed disks must form a star-shaped arrangement, reducing the problem to a
five-dimensional integral, and had estimated $p\approx0.05315646$; Trefethen reported the same value on his
blog~\cite{Tblog}. That estimate is uncertified and, in Chow's words, does not quite reach ten digits.

\begin{theorem}\label{thm:main}
$0.05315645653918<p<0.05315645653939$.
\end{theorem}

This agrees with the Chow--ChatGPT estimate in all eight of its digits. Our computation was done before we read their
answer, and we have not compared the two reductions step by step; ours is organised around the free arcs of the outer
circle. We do not claim the reduction to a low-dimensional integral as new. What we add is a certificate: explicit
error bounds that turn the integral into a proved enclosure. We know of no earlier certified enclosure, but we could not
read Chow's linked derivation in full.

\section{Geometry}

Halve all lengths. The centres then lie in the closed unit disk $\Delta$, at mutual distance at least $1$; a placed centre
$A$ excludes the open unit disk $D_A$ around it.

\begin{lemma}\label{lem:radial}
Almost surely every centre satisfies $|A|<1$, and then $D_A$ contains the origin. Hence, almost
surely, if a point $x\in\Delta$ is admissible, so is $x/|x|$, and another disk fits if and only if some point of the unit
circle is admissible.
\end{lemma}
\begin{proof}
A centre on the boundary circle is an event of probability zero, and $|A|<1$ gives $0\in D_A$. If $sx\in D_A$ for some $s\ge1$, then $x=(1/s)(sx)+(1-1/s)0\in D_A$ by convexity.
\end{proof}

Almost surely every centre has $0<|A|<1$. A centre at radius $r\in(0,1)$ and angle $\theta$ excludes the open arc $|\phi-\theta|<\arccos(r/2)$ of the unit circle. Write a
centre's radius as $r_a=2\sin(\pi/6-a)$ with $0\le a<\pi/6$, so that the half-width of its arc is $h_a=\pi/3+a$. For
two or more centres, a gap $g$ between consecutive centres (in angle) is \emph{open} exactly when $g>h_a+h_b$ for its two
endpoints; no third centre can cut the free arc inside it, because the angular distance from any other centre to that arc
includes an end length and a further separation of at least $\pi/3$, so exceeds $2\pi/3$, more than any arc half-width. So after three placements there are two ways to reach five disks.
\begin{itemize}
\item[A.] Two gaps are open. The fourth centre falls in one of them and the other stays open, so five disks are placed.
\item[B.] One gap is open and it is wide enough to hold two more centres. The conditional chance of success is the area
of the successful positions for the fourth centre divided by the whole admissible area $V_3$.
\end{itemize}
At most two of the three gaps can be open, and the two cases are disjoint.

The admissible area inside an open gap $g$ between consecutive centres $A,B$ is
\begin{equation}\label{eq:F}
F_{ab}(g)=e_a+e_b-E(|A-B|)-\tfrac12\,A\times B,\qquad E(d)=\arcsin\tfrac d2+\tfrac d4\sqrt{4-d^2},\quad e_a=E(r_a),
\end{equation}
by integrating $x\times dx$ around the region bounded by the free outer arc and the two exclusion circles, with $A,B$
in counterclockwise order. Over the free arc the two exclusion circles cross exactly once, at a point $Q$ to the right of
the directed segment $AB$. If the gap $AB$ of a triple $A,B,C$ is open and the other two gaps are closed, the third
centre $C$ changes this area only when it is within distance $1$ of $Q$:
\begin{equation}\label{eq:V3}
V_3=\begin{cases}F,& |C-Q|\ge1,\\ P_{ac}+P_{bc}-2e_c,&|C-Q|<1,\end{cases}
\end{equation}
where $P_{ij}$ is the total open area of the pair $i,j$ (inclusion and exclusion on the region outside $D_C$). The full
derivations, including the exterior-angle count that gives~\eqref{eq:F} and the dominance argument for~\eqref{eq:V3}, are
in \texttt{verify/REPORT.md}.

\section{Four integrals}

Summing over the six arrival orders, the density of the three radial parameters and two angular slacks is
\[
w_aw_bw_c\sum_{\{i,j\}}\frac{1/e_i+1/e_j}{P_{ij}},\qquad w_a=2\sin(2(\pi/6-a)).
\]
The probability $p$ is the sum of four integrals over unit cubes: two for case A (one in which the pair at the closed
gap carries the density, one for the open pairs), case B with the multiplier $W/F$, where $W$ is the successful area for
the fourth centre, and a correction term $W(1/V_3-1/F)$ on the second branch of~\eqref{eq:V3}. A common radial change of
variables, solving the contact condition for $a$ in closed form, puts the first three on cubes with integrands smooth in the interior.

The key step is the correction. Written in coordinates centred at the midpoint of $AB$, its domain is a circular sector
around $Q$ with a simple radial cutoff: with $|A-B|=2\cos\lambda$, the point $C=(\rho\sin\beta,\rho\cos\beta-\sin\lambda)$
must satisfy
\[
|A-B|\ge\sqrt3,\qquad|\beta|\le\tfrac\pi6-\lambda,\qquad 2\sin(\lambda+|\beta|)\le\rho\le1 .
\]
Integrating the correction on this domain, instead of inside the panels of the other integrals, removes the only place
where an integrand changes formula. All four integrands are then analytic in the interiors of their cubes; at the few singular corners the certificate bounds
a box by the range of the integrand times its volume, and the ends of the cubes are cut off with explicit tail bounds.

\section{Certification}

On a box, rescale each coordinate to $[0,1]$. If $M_{i,k}$ bounds the absolute coefficient of order $2k$ of the Taylor
expansion in coordinate $i$ about every point of the box, then a $k$-node Gauss--Legendre rule in that coordinate has
error at most $M_{i,k}/\bigl((2k+1)\binom{2k}{k}^2\bigr)$, by Hermite interpolation at the nodes. For the tensor rule the
one-dimensional errors add, since every other normalised quadrature operator has norm one. The program \texttt{cert.cpp}
computes the coefficients $M_{i,k}$ by interval Taylor arithmetic of degree $16$ (sums, products, quotients, square
roots and compositions with $\sin,\cos,\arctan,\arcsin$ and $E$ via their derivative recurrences), with IEEE~754 directed
rounding and MPFR-checked constants. Boxes whose test fails are bisected. The Gauss nodes and weights are certified by
exact rational sign changes of the Legendre recurrence (\texttt{gl.py}). The omitted ends of the cubes contribute less
than $1.405\times10^{-14}$, by explicit bounds on the integrands there.

\begin{table}[h]\centering\small
\begin{tabular}{lllr}\toprule
integral & value enclosure & quadrature error & boxes\\\midrule
A, closed pair & $[0.0095852668391749,\,0.0095852668391814]$ & $1.446\cdot10^{-15}$ & 1\,726\\
A, open pairs & $[0.0405295153138332,\,0.0405295153138468]$ & $3.778\cdot10^{-15}$ & 20\,911\\
B, before correction & $[0.0030355123396510,\,0.0030355123396860]$ & $2.811\cdot10^{-14}$ & 202\,365\\
B, correction & $[0.0000061620465892,\,0.0000061620465899]$ & $2.426\cdot10^{-14}$ & 200\,667\\\bottomrule
\end{tabular}
\end{table}

The total quadrature error is below $5.76\times10^{-14}$. Adding the enclosures, the errors and the tails gives
Theorem~\ref{thm:main}.

\section{Checks}

\begin{itemize}
\item An independent simulation, sharing no code with the certificate, samples each new centre exactly uniformly on the
admissible region (proposals on the free arcs of Lemma~\ref{lem:radial}, radius at least $1-\min|C_i|$, rejection) and
stops by the exact arc test; Chen and Holmes-Cerfon likewise use the boundary of the available region to identify where a new disk can go and
concentrate proposals there~\cite{CHC}. In $2\times10^8$ trials it gave $0.0531591\pm0.0000159$, $0.17$ standard errors from the
certified value. Three trials hit the sampler's cap on rejections and were counted as stopped, which moves the estimate by
at most $1.5\times10^{-8}$. The fractions for three, four and five disks are $0.173$, $0.774$, $0.053$, close to
Trefethen's reported split of about $18\%$, $77\%$ and $5\%$. The simulation corroborates the value; the proof rests on the certificate alone.
\item Ordinary quadrature in the original coordinates, evaluating the switch~\eqref{eq:V3} pointwise, gives
$0.053156456521919$ at order 32, and the area formulas agree with a ray-by-ray integration to within $3\times10^{-12}$ on 1\,158 test configurations, 225 of
them with the correction active.
\end{itemize}

\section*{Acknowledgement}
Trefethen posed the problem; Pinelis, Weber and Bolan made early observations on MathOverflow; Chow and ChatGPT gave the
first eight-digit estimate. The mathematics, programs and text of
this note were produced with AI assistance. OpenAI's Codex (gpt-6.3-astra) found the reduction, the correction domain and
the certificate. Anthropic's Claude (Opus 5.5) checked the geometry, wrote the independent simulation and drafted the
text. The author takes responsibility for the content.

\end{document}